\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\sumset}{\Sigma}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\title{The largest subset-sum shortfall\\after bounded deletions}
\author{Contributed by Jaden Wong}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given a sorted finite list of nonnegative integers, remove at most $k$ entries and choose an integer target between zero and the sum of the survivors. We give an exact prefix-sum formula for the largest shortfall of the best subset sum below the target. Descending greedy selection achieves the same worst-case shortfall. A consecutive block of deletions and the integer immediately below a surviving weight certify every positive maximum. We invert the formula to determine the largest permissible deletion budget and derive the componentwise largest list with a prescribed tolerance. Other consequences cover restricted deletion patterns, signed weights, and approximation from either side. Lean formalizations verify the central bound and the extremal construction.
\end{abstract}

\section{A finite coverage problem}
The weights $1,1,2,4,5,14,16$ represent every integer from $0$ to $43$ as a subset sum. One can check coverage while reading the list from left to right. The first four weights cover every target through $8$. The weight $5$ extends this to $13$, so the next weight, $14$, starts a new interval just where the old interval ends. The final weight extends the range to $43$. Now remove the $5$. The remaining entries below $14$ total only $8$. At the target $13$ the best representation falls five units short. Is this the worst choice among all seven possible losses and all targets in their respective surviving ranges?

There are two reasons the answer need not be evident from a single missing weight. Removing a large weight can reduce the upper end of the range so much that some difficult targets cease to be relevant. Removing an interior weight, as in the example, can expose a gap that is still inside the range. Also, a target can admit many representations. Ruling out a better choice ordinarily sounds harder than finding one feasible subset. Here one prefix calculation will do both jobs.

Let $A=(a_1,\ldots,a_n)$ with $0\le a_1\le\cdots\le a_n$ integral. A deletion removes an occurrence. Equal weights with different indices can therefore be removed independently. Write $S_0=0$ and $S_i=\sum_{h=1}^i a_h$. For a surviving sublist $B$, write $P(B)$ for its total weight and $\sumset(B)$ for its subset sums, including the empty sum. The target $t$ is an integer in $[0,P(B)]$. Define the best one-sided shortfall by
\begin{equation}
 e(B,t)=t-\max\{s\in\sumset(B):s\le t\}.
 \label{eq:error}
\end{equation}
The maximum exists because zero is always a candidate. If the only target is zero, the shortfall is zero. Define $g(B,t)$ in the same way using the sum produced by scanning $B$ in descending order and accepting each weight that fits the residual target. Thus $e(B,t)\le g(B,t)$ for every individual instance.

For $k\ge0$ put $q_i(k)=\max(0,i-1-k)$ and write $[x]_+=\max(x,0)$. Our quantity is
\begin{equation}
 D_k(A)=\max\Bigl(\{0\}\cup\bigl\{[a_i-1-S_{q_i(k)}]_+ : 1\le i\le n\bigr\}\Bigr).
 \label{eq:deficit}
\end{equation}
If position $i$ survives, at least $q_i(k)$ of its predecessors must survive. Their total is smallest when one removes the largest allowable predecessors. That fact accounts for the shift by $k$ in the prefix index. The subtraction by one comes from working with integer targets just below the next attainable weight.

\begin{theorem}\label{thm:main}
Over all deletions of at most $k$ entries and all integral targets in the surviving range,
\[
 \max_{B,t}e(B,t)=\max_{B,t}g(B,t)=D_k(A).
\]
If $D_k(A)>0$, take any maximizing index $i$ in \eqref{eq:deficit}. Delete the entries in positions $q_i(k)+1,\ldots,i-1$ and take $t=a_i-1$. This realizes both maxima.
\end{theorem}
The order of choices matters. The deleted positions and the target may depend on one another. Once both are fixed, the subset is chosen from the survivors. The theorem gives a uniform guarantee for that last choice, as well as an explicit first and second choice showing its limit. In particular it answers a question about an entire list with one scan of its prefix sums.

\paragraph{Relation to complete sequences and partitions.}
J.~L.~Brown's criterion for an infinite nondecreasing sequence of positive integers to represent every positive integer compares each entry with one plus the preceding sum \cite{brown}. The finite zero-tolerance prefix test is its familiar counterpart. For positive parts, the more general fixed-list tolerance test below is precisely the $r=1$ case of Bruno and O'Shea's characterization of relaxed complete partitions \cite[Theorem~1]{bruno}. Their $r$ bounds the number of copies of a part available for representation. Here each occurrence can be used once, and $k$ counts the occurrences that can be lost beforehand. T.~C.~Brown and Weiss studied survival of completeness under deletions for infinite sequences, including the Fibonacci sequence \cite{weiss}. Our finite calculation keeps track of the exact size of a gap, allows the target range to shrink with the surviving total, and returns a witness for a specified finite list.

\section{A single surviving list}
First fix $B=(b_1,\ldots,b_m)$ in increasing order and let $P_j=b_1+\cdots+b_j$, with $P_0=0$. Each integer $s\in\sumset(B)$ serves all integral targets in $[s,s+d]$ with shortfall at most $d$. Thus a tolerance of $d$ is sufficient precisely when the union of these short intervals covers $[0,P_m]\cap\mathbb Z$. If $u<v$ are consecutive distinct subset sums, the targets $u,u+1,\ldots,v-1$ have shortfalls $0,1,\ldots,v-u-1$. It follows that the worst shortfall counts missing integers between consecutive attainable sums. Both endpoints of the full range are always attained.

\begin{lemma}\label{lem:fixed}
For a fixed list $B$ and nonnegative integer $d$, all targets have best shortfall at most $d$ if and only if
\begin{equation}
 b_j\le P_{j-1}+1+d\qquad (1\le j\le m).
 \label{eq:fixed}
\end{equation}
Whenever these inequalities hold, descending greedy selection has shortfall at most $d$ at every target.
\end{lemma}
\begin{proof}
Suppose an inequality fails at $j$. For $t=b_j-1$, every entry from position $j$ onward exceeds $t$. All available entries before $j$ together sum to $P_{j-1}<t-d$. The target lies in the permitted range since $P_m\ge b_j$. This produces a failure for the best subset and hence for greedy selection.

Conversely, assume \eqref{eq:fixed}. Use induction on the list length, starting with the empty list and target zero. For a nonempty list write $b=b_m$ and $P=P_{m-1}$, so $0\le t\le P+b$. If $t\ge b$, greedy takes $b$ and leaves target $t-b$ in $[0,P]$. The smaller list satisfies the same inequalities and the induction bound applies to that residual target. Adding $b$ back changes neither the residual shortfall nor the bound.

If $t<b$ and $t\le P$, greedy skips $b$ and again faces a target covered by induction. The only other case is $P<t<b$. Here the combined weight of the smaller entries is less than $t$, and greedy will take them all. Indeed, after taking any initial segment of the descending scan the remaining total still fits the remaining target. The final shortfall is $t-P\le b-1-P\le d$. This treats all integral targets, including $t=b$ and $t=P$.
\end{proof}

There is also a geometric proof of the existence assertion. Write $C$ for the attainable set before appending $b$. The new set is $C\cup(b+C)$. After adjoining to each sum all the next $d$ integers, the first copy covers $[0,P+d]$ and the translated copy covers $[b,b+P+d]$, by induction. The extra $d$ points beyond $P$ come from the attainable endpoint $P$. The two integer intervals join as soon as $b\le P+d+1$. If they fail to join, $P$ and $b$ are consecutive attainable endpoints. Sorting guarantees that later weights cannot enter the open interval between them. The greedy proof above additionally specifies which subset to take for an arbitrary target.

\paragraph{A pointwise distinction.}
On $B=(3,4,5)$ the reachable set in increasing order is
\[
 0,\ 3,\ 4,\ 5,\ 7,\ 8,\ 9,\ 12.
\]
At $t=7$ the best subset is $\{3,4\}$, while descending greedy takes $5$ and leaves residual $2$. At $t=2$ both methods must return zero. The first prefix inequality of \eqref{eq:fixed} forces $d\ge2$ and $d=2$ satisfies the other two. Thus the two methods attain the same maximum, although the sets of targets at which they make an error differ. This example also explains why the formula concerns absolute additive error. At a small target below the first positive weight, even a small additive shortfall can be the entire target.

\section{From one list to all deletion patterns}
Fix an original index $i$ and suppose it survives. Among positions $1,\ldots,i-1$ at most $k$ can be deleted. At least $q=q_i(k)$ survive. Number the surviving predecessors $j_1<\cdots<j_r$. Since $j_\ell\ge\ell$ and the weights are nondecreasing,
\begin{equation}
 \sum_{\ell=1}^{r}a_{j_\ell}\ \ge\
 \sum_{\ell=1}^{q}a_{j_\ell}\ \ge\ S_q .
 \label{eq:minprefix}
\end{equation}
The first inequality uses nonnegativity. Equality is attained by keeping the first $q$ positions and removing positions $q+1$ through $i-1$. Entries after $i$ can all be left untouched. If $q=i-1$, the deleted block is empty. If $q=0$, all predecessors can be removed.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $B$ be an arbitrary admissible surviving list. For an entry $b_j=a_i$, its surviving prefix has weight $P_{j-1}\ge S_{q_i(k)}$ by \eqref{eq:minprefix}. Definition \eqref{eq:deficit} implies $a_i\le1+D_k(A)+S_{q_i(k)}$. Hence $b_j\le1+D_k(A)+P_{j-1}$. Lemma~\ref{lem:fixed} with $d=D_k(A)$ now gives the upper bound simultaneously for every surviving list and both selection rules.

If the displayed maximum in \eqref{eq:deficit} is positive, choose a maximizing $i$ and delete the stated block. Write $q=q_i(k)$. All survivors from position $i$ onward exceed $t=a_i-1$. All the earlier survivors together sum to $S_q$, and $S_q<t$ by positivity. Thus the best attainable sum below $t$ is exactly $S_q$. Greedy attains that same sum by skipping the large entries and taking every predecessor. The common shortfall is $a_i-1-S_q=D_k(A)$. If $D_k(A)=0$, target zero witnesses equality. This last case also treats the original empty list.
\end{proof}

The proof has two different uses of the maximizing position. To rule out a shortfall larger than $D_k(A)$, one must bound the preceding mass at \emph{every} position that could survive. To attain a positive maximum, it suffices to realize the least possible preceding mass at \emph{one} position. There is no need to realize all the prefix minima in a common deletion pattern. For example, when $k=1$ the minimum prefix before $a_6$ may require losing $a_5$, whereas the minimum before $a_7$ may require losing $a_6$ itself.

\begin{corollary}\label{cor:exact}
If $0\le k<n$, the same maximum holds when exactly $k$ entries must be deleted.
\end{corollary}
\begin{proof}
The upper bound follows by inclusion. If $D_k(A)>0$ and $i-1\ge k$, the witness already uses exactly $k$ deletions. If $i-1<k$, it removes all $i-1$ predecessors. Delete a further $k-(i-1)$ entries strictly after $i$. There are enough because $k\le n-1$. The surviving entry $a_i$ still places $a_i-1$ inside the target range, and all later survivors are too large to improve its representation. If $D_k(A)=0$, any deletion set of size $k$ and target zero work.
\end{proof}
The restriction $k<n$ is essential for the exact-deletion statement. With exactly $n$ deletions the only target is zero. With at most $n$ deletions one may keep a single largest weight and ask for the integer just below it. More generally, for $n\ge1$ and $k\ge n-1$, all the prefix indices in \eqref{eq:deficit} are zero and $D_k(A)=[a_n-1]_+$. Repeated maxima and zero weights require no tie-breaking.
\section{Computing and checking an answer}
For one budget and a sorted array the formula has a direct implementation. The following pseudocode uses one-based indexing for weights and sets the sum of an empty segment to zero. It records the leftmost maximizing position in case of a positive tie.
\begin{verbatim}
prefix[0] = 0
for i from 1 to n:
    prefix[i] = prefix[i-1] + weight[i]
best = 0
index = absent
for i from 1 to n:
    q = max(0, i-1-k)
    loss = weight[i] - 1 - prefix[q]
    if loss > best:
        best = loss
        index = i
return best, index
\end{verbatim}
The computation takes $O(n)$ additions, comparisons and index operations after sorting. Storing the prefix array takes $O(n)$ words. For a single fixed $k$ one can instead maintain a running $S_q$ if the sorted input is accessible by index. As $i$ increases by one, $q$ either stays zero or increases by one. In the latter case add $a_q$ before evaluating the next loss. The position and size of the best loss then use only constant additional storage. These bounds count arithmetic operations. For very large integer weights the bit cost of summation also depends on the bit length of $S_n$.

A positive answer has a short certificate. Give the input, $k$, and the index $i$. Reconstruct $q$, sum the first $q$ entries, check that at most $k$ positions are in the deleted block, and verify
\[
  S_q<a_i-1,\qquad D_k(A)=a_i-1-S_q .
\]
This witnesses a gap of the claimed size. To certify maximality as well, scan every original position $j$ and check $a_j\le1+D_k(A)+S_{q_j(k)}$. Both parts matter. An example of a gap supplies a lower bound even when a larger gap occurs elsewhere. The scan is an upper-bound certificate and applies to exponentially many possible surviving lists.

\paragraph{The seven-weight list.}
Here $S_0,\ldots,S_7$ are $0,1,2,4,8,13,27,43$. The columns give the individual contributions to \eqref{eq:deficit}. A row compares different certificates available to the same deletion budget.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{\quad}r@{}}
\toprule
$a_i$ & 1 & 1 & 2 & 4 & 5 & 14 & 16 & $D_k$\\
\midrule
$k=0$ &0&0&0&0&0&0&0&0\\
$k=1$ &0&0&0&1&0&5&2&5\\
$k=2$ &0&0&1&2&2&9&7&9\\
$k=3$ &0&0&1&3&3&11&11&11\\
$k=4$ &0&0&1&3&4&12&13&13\\
$k=5$ &0&0&1&3&4&13&14&14\\
$k=6$ &0&0&1&3&4&13&15&15\\
\bottomrule
\end{tabular}
\end{center}
At $k=1$, the entry $14$ gives $14-1-S_4=5$. The two largest entries illustrate the role of the surviving prefix. Removing $14$ instead leaves $13$ units before $16$, so the target $15$ can miss by only two at that cut. With two deletions remove $4$ and $5$. The attainable endpoints $4$ and $14$ then enclose exactly nine missing integers. Three deletions give the first tie for the maximum. At $14$ erase $2,4,5$ and target $13$ with the two surviving ones. At $16$ erase $4,5,14$ and target $15$ with the surviving total $4$. Both patterns give shortfall $11$ and operate on different intervals.

There is no general reason for the increases in $D_k$ to be constant. The same row maximum can move from one column to another. In the example the first additional deletion costs five units, the next four, and the next two. Even a single column can stay at zero for several rows before increasing. For instance, for $A=(1,1,1,4)$ the first increase comes from the last column, while any number of extra copies of $1$ placed before the $4$ can delay that increase. This dependence on repeated entries is one reason to retain positions in a certificate.

\section{Inverting a tolerance requirement}
Suppose an application fixes the allowable shortfall $d$ and asks how many entries can safely go missing. Running the forward calculation for successive values of $k$ would answer that question. There is also a formula with the tolerance as input. For each $i$ set $r_i=a_i-1-d$. Positions with $r_i\le0$ impose no condition. For $r_i>0$ define
\[
 h_i=\min\{j:0\le j\le i-1,\ S_j\ge r_i\}
\]
whenever the set on the right is nonempty. This index measures the length of the lightest original prefix that still supplies the mass required at position $i$. Using the \emph{first} suitable index matters when zero weights make several prefix sums equal.

\begin{proposition}\label{prop:inverse}
A position with $r_i>S_{i-1}$ rules out tolerance $d$ even at $k=0$. Otherwise, for budgets restricted to $0,\ldots,n$, the largest permissible budget is
\begin{equation}
 K(d)=\min\Bigl(\{n\}\cup\{\,i-1-h_i:r_i>0\,\}\Bigr).
 \label{eq:inverse}
\end{equation}
Every budget from zero through $K(d)$ is permissible.
\end{proposition}
\begin{proof}
For position $i$ the requirement is $S_{q_i(k)}\ge r_i$. Its largest available prefix sum is $S_{i-1}$. If $r_i>0$ and $h_i$ exists, then $h_i\ge1$ and monotonicity of the prefix sums gives $S_{q_i(k)}\ge r_i$ exactly when $q_i(k)\ge h_i$. The latter inequality is equivalent to $k\le i-1-h_i$. Intersect the bounds from all positive $r_i$ with $[0,n]$. The extra entry $n$ in the minimum covers the case where every $r_i$ is nonpositive.
\end{proof}
A convenient implementation first computes the prefix sums. The thresholds $r_i$ are nondecreasing. As $i$ increases, maintain a pointer to the first prefix reaching $r_i$. Start it at zero and move it forward only while the current prefix is insufficient. A pointer that would have to move past $i-1$ signals the failure case in the proposition. Otherwise retain the smallest bound $i-1-h_i$ so far. The pointer makes at most $n$ forward moves during the entire scan. This computes $K(d)$ using $O(n)$ arithmetic operations, independently of how large the allowable budget is.

For the seven-weight example take $d=6$. Only $14$ and $16$ impose a positive requirement. For $14$ the threshold is $7$, first reached at $S_4=8$, so $k\le5-4=1$. For $16$ the threshold is $9$, first reached at $S_5=13$, so $k\le6-5=1$ also. Either index alone certifies that two deletions can exceed a tolerance of six. If $d=9$, the thresholds drop to $4$ and $6$, first reached at $S_3$ and $S_4$. Both bounds then become two. This computation recovers the appropriate rows of the earlier table while reading each prefix only once.

\section{Designing the largest list at a fixed tolerance}
Change the input again. Suppose the length $n$, the budget $k$ and the tolerance $d$ are prescribed, but the weights themselves may be chosen. Which sorted list can carry the largest total weight before any deletion? Let $c=d+1$, set $U_0=0$, and recursively define
\begin{equation}
 u_i=c+U_{\max(0,i-1-k)},\qquad U_i=U_{i-1}+u_i .
 \label{eq:design}
\end{equation}
At each step this takes the largest weight allowed by the robust prefix inequality for the part of the list constructed so far. Since the chosen weight contributes to later prefix sums, a local upper bound by itself is insufficient to justify the optimality of the entire construction. The following induction makes this dependence explicit.

\begin{theorem}\label{thm:design}
For every $n\ge0$, the list $(u_1,\ldots,u_n)$ is nondecreasing and has worst-case shortfall at most $d$. Every other feasible nondecreasing list $A$ of length $n$ satisfies $a_i\le u_i$ for all $i$. Consequently $U_n$ is the greatest possible original total weight, and the maximizing sorted list is unique.
\end{theorem}
\begin{proof}
All $u_i$ are positive. As $i$ increases, the index in \eqref{eq:design} is nondecreasing, as are the sums $U_j$. Hence the weights are nondecreasing. Each defining inequality of Theorem~\ref{thm:main} is an equality before taking the positive part, with $a_i-1-S_{q_i(k)}=d$. Thus the constructed list is feasible, including when $n=0$.

For any other feasible sorted list, suppose $a_j\le u_j$ for $j<i$. Then $S_q\le U_q$ for $q=q_i(k)$ because $q<i$. The coverage requirement gives $a_i\le c+S_q\le c+U_q=u_i$. This induction includes $i=1$, where $q=0$. Summing coordinatewise proves the bound for the total. If any coordinate is strictly smaller, no other coordinate can compensate for it, so equality of totals forces equality in every position.
\end{proof}

All of the first $k+1$ entries, when present, equal $c$. Subtracting consecutive equations in \eqref{eq:design} gives the simpler update
\begin{equation}
 u_i=u_{i-1}+u_{i-1-k}\qquad(i\ge k+2).
 \label{eq:rec}
\end{equation}
The new weight can grow by the weight added to the guaranteed prefix sum as the cut moves one place. For $k=0$ every new term doubles its predecessor. For $k=1$ the initial terms are $c,c$, followed by the scaled Fibonacci sequence. For $k=2$ three initial copies of $c$ are necessary for the maximizing construction. Here is the full comparison for ten entries and zero tolerance.
\begin{center}
\begin{tabular}{@{}c@{\quad}rrrrrrrrrr@{\quad}r@{}}
\toprule
$k$ & $u_1$ & $u_2$ & $u_3$ & $u_4$ & $u_5$ & $u_6$ & $u_7$ & $u_8$ & $u_9$ & $u_{10}$ & $U_{10}$\\
\midrule
0 &1&2&4&8&16&32&64&128&256&512&1023\\
1 &1&1&2&3&5&8&13&21&34&55&143\\
2 &1&1&1&2&3&4&6&9&13&19&59\\
3 &1&1&1&1&2&3&4&5&7&10&35\\
\bottomrule
\end{tabular}
\end{center}
For $n=10$, exact coverage after any single loss reduces the greatest original total from $1023$ to $143$. These totals describe the \emph{original} lists. If the quantity of interest is instead the least surviving total, delete the $k$ largest entries, or all entries when $k\ge n$. For the extremal list the least surviving total is $U_{\max(0,n-k)}$. The componentwise upper bound proves that the same design maximizes this second objective too, although other lists may tie when their smaller coordinates agree. With $n=10$, $k=1$ and $d=0$, the maximum guaranteed surviving range is therefore $[0,88]$, since the last Fibonacci weight $55$ can be lost. Once the actual deletion is known, complete coverage extends to the actual surviving total, which can exceed $88$.

\paragraph{Scaling the tolerance.}
For fixed $k$ the recurrence is linear in $c$, so the maximizing list for tolerance $d$ is $(d+1)$ times the list for tolerance zero. More generally, suppose $A$ has a positive weight, and let $h\ge1$ be an integer. Scaling every weight by $h$ multiplies the spacing between distinct consecutive sums by $h$. On any surviving list with a positive weight, its largest shortfall therefore changes from $E$ to $h(E+1)-1$. A budget of at most $k$ always allows the undeleted list, so
\begin{equation}
 D_k(hA)=h\bigl(D_k(A)+1\bigr)-1 .
 \label{eq:scale}
\end{equation}
To see explicitly why the case $D_k(A)=0$ causes no exception here, retain the original list. Its subset sums cover its entire positive range, so at least one pair of consecutive attainable sums is a unit apart. After scaling, that pair has $h-1$ intervening missing integers. If $A$ consists entirely of zeros, every range is a singleton and both shortfalls are instead zero. For $k=0$, the doubling design in \eqref{eq:rec} and its scaling also follow from the fixed-list inequalities of Bruno and O'Shea \cite{bruno}.
\section{Restricted deletion patterns}
Sometimes the number of losses alone overstates what can happen. A weight may be protected, or several weights may be removed together. The proof of Theorem~\ref{thm:main} also gives an exact formula for an arbitrary nonempty family $\mathcal F$ of allowed deletion sets. Regard each member $J\subseteq\{1,\ldots,n\}$ as a set of positions to remove. A position $i$ is usable in the formula if at least one $J\in\mathcal F$ leaves $i$ intact. For each such $i$ define
\begin{equation}
 L_i(\mathcal F)=
 \min_{\substack{J\in\mathcal F\\i\notin J}}\ 
 \sum_{\substack{j<i\\j\notin J}} a_j .
 \label{eq:family}
\end{equation}
Conditioning on survival of $i$ is essential. For example, suppose a group of weights including $a_i$ can be deleted only as a unit. One cannot use a deletion of that group to make its predecessors disappear while retaining $a_i$ as the right endpoint of a gap.

\begin{proposition}\label{prop:family}
For deletions in $\mathcal F$, the common worst shortfall for optimal and descending greedy selection is
\[
  \max\bigl(\{0\}\cup\{[a_i-1-L_i(\mathcal F)]_+: i\text{ is usable}\}\bigr).
\]
If this value is positive, choose a maximizing position $i$, any minimizing deletion set in \eqref{eq:family}, and target $a_i-1$.
\end{proposition}
\begin{proof}
Every allowed survivor containing $a_i$ has at least $L_i(\mathcal F)$ units before that entry. Lemma~\ref{lem:fixed} gives the upper bound. The minimum in \eqref{eq:family} is attained because the family is finite. At the stated target a minimizing deletion set leaves all preceding survivors available and their total is strictly below the target. Each later survivor is at least $a_i$ and cannot help. This proves sharpness. When all positions are unusable, every surviving list is empty and the displayed maximum gives zero.
\end{proof}
An equivalent way to derive this result is to apply the fixed-list formula separately to each $J$, then maximize first over its surviving positions. This gives a maximum over pairs $(i,J)$ with $i\notin J$. Reversing the order of the finite maxima yields \eqref{eq:family}. This explanation makes clear why the minimum can use a different $J$ at each cut. The formula reduces a search over targets and subsets to a collection of prefix optimization problems. The cost of solving those problems depends on how $\mathcal F$ is specified.

\paragraph{Different costs for different losses.}
Suppose deleting position $j$ costs a positive integer $c_j$ and the total cost is at most $C$. At a fixed cut $i$ there is no advantage to spending any of this budget at $i$ or later when minimizing the surviving prefix. Let $V_r(b)$ be the greatest weight removable from the first $r$ entries with budget at most $b$. Then
\[
 L_i=S_{i-1}-V_{i-1}(C).
\]
To compute all those quantities set $V_0(b)=0$ for $0\le b\le C$. If $b<c_r$ then $V_r(b)=V_{r-1}(b)$. For $b\ge c_r$,
\[
 V_r(b)=\max\{V_{r-1}(b),\, a_r+V_{r-1}(b-c_r)\}.
\]
The two terms correspond to keeping and deleting entry $r$. In particular, the second term uses the row for $r-1$, which prevents charging for the same occurrence twice. This is the usual zero-one knapsack recurrence. Computing a row before moving to the next position gives $O(n(C+1))$ arithmetic operations and $O(C+1)$ memory if only the answer is wanted. A table of predecessor choices can additionally recover an extremal deletion pattern.

Take weights $(1,2,4,8)$ with deletion costs $(1,3,1,3)$ and budget $C=2$. Positions of weight $2$ and $8$ are protected by their cost. Before the cut at $8$ the worst admissible loss consists of $1$ and $4$, leaving precisely $2$. The target $7$ then falls five short. At the cut at $4$, one may remove $1$ while retaining $4$, but $2$ must survive. That cut contributes at most $4-1-2=1$. The cut at $2$ contributes at most one and the initial cut at $1$ contributes zero. Thus the exact maximum is five. The critical erased positions are separated by a protected one. The consecutive-block witness of the unit-cost theorem need not remain valid under a cost constraint.

\paragraph{One possible failure group.}
If the indices are partitioned into groups and at most one whole group may fail, a simpler calculation suffices. For each cut $i$, exclude the group containing $i$. Among the other groups, find the largest total weight present strictly before $i$, using zero if there is no such weight. Subtract that maximum from $S_{i-1}$ to obtain $L_i$. In particular, if all positions belong to one group, conditioning on $i$ surviving forces every predecessor to survive. The only possible lists are the original list and the empty list, and the worst shortfall equals that of the original list. Merely bounding losses by the size of the largest group could give a much weaker conclusion.

\section{Different target conventions}
The target range and the direction of approximation are part of the mathematical statement. Some changes can be handled exactly with the same formula. Others alter the quantity being optimized.

\paragraph{Approximating from above.}
For a fixed surviving list, complementing a selected subset in the full list sends its sum $s$ to $P(B)-s$. Hence the set of attainable sums is symmetric about $P(B)/2$. The least overshoot at $t$ equals the least undershoot at $P(B)-t$. Since the reflection permutes all integral targets in the range, the worst overshoot is $D_k(A)$ after maximizing over deletions. The symmetry also gives an algorithm that produces a feasible upper approximation. Run descending greedy at $P(B)-t$ and take the complement of the chosen subset. Its sum lies at least at $t$, and its excess is bounded by $D_k(A)$.

\paragraph{Approximating from the nearer side.}
Let $\rho(B,t)=\min_{s\in\sumset(B)}|t-s|$. For consecutive distinct subset sums $u<v$, the largest nearest distance at an integral target in $[u,v]$ is $\floor{(v-u)/2}$. The largest one-sided shortfall on that interval is $v-u-1$. The endpoint calculation therefore gives
\[
 \max_{B,t}\rho(B,t)=\left\lceil D_k(A)/2\right\rceil .
\]
When a surviving list contains a single attainable sum, both distances are zero directly. In the worked example with one loss, removing $5$ creates the spacing from $8$ to $14$. Its midpoint $11$ is three units from an attainable sum on either side. The one-sided extremal target $13$, by contrast, is only one unit from $14$. The correct target for a sharpness example can change when the error criterion changes.

\paragraph{Signed entries.}
Consider a list of arbitrary integers $x_1,\ldots,x_n$, with each occurrence still usable at most once. For a fixed survivor $B$ let $m(B)$ be the sum of its negative entries and $M(B)$ the sum of its positive entries. Use the full integral target range $[m(B),M(B)]$. Denote by $|B|$ the list of the absolute values of its entries. Then
\begin{equation}
 \sumset(B)=m(B)+\sumset(|B|).
 \label{eq:signed}
\end{equation}
To see this, start with all negative entries selected and no positive entries selected. Adding a positive entry raises the sum by its magnitude. Removing a selected negative entry also raises the sum by its magnitude. Each occurrence supplies one independent binary choice, so every subset of magnitudes occurs under this correspondence. Zero entries can be toggled freely. Translating targets by $-m(B)$ sends the signed range onto $[0,P(|B|)]$ and preserves distances and the order of sums. Consequently the worst one-sided shortfall under at most $k$ deletions equals $D_k$ of the sorted absolute values. A subset of magnitudes returned by greedy determines the signed subset by the same toggling rule.

For instance, take signed weights $(-5,2,4)$ and delete $2$. The signed survivor sums are $-5,-1,0,4$. Translating by $5$ gives $0,4,5,9$, the subset sums of $(4,5)$. The signed target $3$ corresponds to $8$ in the translated problem, and either representation has best shortfall three. On the full sorted magnitude list $(2,4,5)$ with one loss, the three contributions in \eqref{eq:deficit} are $1,3,2$. Hence no other single deletion produces a larger error.

\paragraph{Targets beyond the surviving total.}
If targets were instead taken up to the \emph{original} total $S_n$, a target above $P(B)$ could always choose all survivors and would miss by $t-P(B)$. For that convention the exact worst shortfall would be
\[
  \max\{D_k(A),\, S_n-S_{\max(0,n-k)}\}.
\]
The second term is attained by deleting the largest allowable weights and requesting the original total. The first is attained at a target already in the surviving range. This simple modification illustrates why an endpoint convention cannot be inferred from the deletion budget.

\section{Verification of the formula and examples}
The formal development uses natural numbers and lists ordered from largest to smallest. It encodes the attainable subset sums and the admissible deletion patterns as two separate inductive relations. A proof of attainability makes a take-or-skip choice for each occurrence. A proof that a list survives uses one unit of budget each time it skips an occurrence from the original list. It may terminate with unused budget. Keeping these two choices distinct prevents a proof from spending a deletion to avoid an inconvenient weight while it is constructing a subset.

For a descending list with head $a$ and tail $X$, the recursive formula in Lean is
\[
 \operatorname{deficit}(k,a::X)=\max\left\{
 [a-1-P(\operatorname{drop}_k X)]_+,\ 
 \operatorname{deficit}(k,X)\right\},
\]
with value zero on the empty list. Here $\operatorname{drop}_k$ discards up to $k$ leading entries. In this ordering those are the largest predecessors in the ascending version. The arithmetic uses natural subtraction, which implements the positive part. The upper-bound theorem proves that $t$ is at most the greedy sum plus this deficit for every allowed survivor. A separate theorem constructs a failing survivor and target for every smaller tolerance. Its witness target lies strictly below the current head bound, allowing larger entries to be restored in the induction without filling the gap.

The statement \texttt{robust\_coverage\_iff} joins the two implications. It quantifies over every admissible survivor and every target through its total, and requires the approximating sum to be attainable and no larger than the target. For Theorem~\ref{thm:design}, the formal development also proves that the recursively constructed list is sorted, satisfies the deficit bound, and dominates every list satisfying the bound coordinate by coordinate. Uniqueness of the maximizing total then follows by summing the coordinate inequalities as in the written proof. The inverse formula, restricted-family examples, and changes of target convention have direct proofs in the preceding sections.

An independent finite check constructs reachable sets by the update $C\leftarrow C\cup(a+C)$ from $C=\{0\}$. For each surviving list it sorts the distinct attainable sums and counts integers between neighbors. Separately it evaluates the descending greedy rule target by target. For a given original list it enumerates all masks of surviving positions and groups the two errors by deletion count. Prefix maxima over these groups give the answers for every at-most budget without using \eqref{eq:deficit} to compute either error.

The comparison covers every nondecreasing list with entries in $\{0,\ldots,6\}$ and length from zero through six. For each length $n$ it tests $k=0,\ldots,n+1$, including a budget above the number of occurrences. This gives $1{,}716$ lists and $12{,}441$ list--budget pairs, in addition to the seven-weight example. The exact proof applies to arbitrary sizes. The enumeration checks small conventions that can be easy to mistranscribe, particularly the difference between spacing and shortfall and the use of the surviving total as the last admissible target.

\paragraph{Provenance.}
OpenAI Codex drafted the manuscript and the formalization. Lean~4.19.0 with its standard library checked the main coverage theorem and the extremal construction. The verification used two separate Lean processes, with trust level zero and warnings treated as errors for the second run.

\end{document}